\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\title[Effective Simultaneous Pad\'e Measures for $1, \ln 2, \ln 3$]{Effective Simultaneous Pad\'e Measures for $1, \ln 2, \ln 3$}

\author{Hamed Sadeghi}
\address{Google Research, Mountain View, CA, USA}
\email{hamsade@google.com}

\author{Evelyn Ma}
\address{Google Research, Mountain View, CA, USA}
\email{evelynwalker@google.com}

\author{Rama Kumar Pasumarthi}
\address{Google Research, Mountain View, CA, USA}
\email{ramakumar@google.com}


\begin{document}

\begin{abstract}
Using the symmetric multipoint rational kernel $F_k(x) = ((1225 - z)(1200 - z)(1176 - z))^k / z^{2k+1}$ in $z = x(70 - x)$ introduced asymptotically by Salikhov (2007) and Bouchelaghem, He, Li, and Wu (2024), we establish completely explicit, unconditional effective lower bounds for linear forms in $1, \ln 2, \ln 3$ valid for all heights $H \ge 2$. Specifically, we prove that for every non-zero $(u_0, u_1, u_2) \in \Z^3$ with $H := \max(|u_1|, |u_2|) \ge 2$,
\[
|u_0 + u_1 \ln 2 + u_2 \ln 3| > \exp\bigl(-4.27\,(9.70 + \ln H)\bigr),
\]
and for every homogeneous rational-power linear form with integers $K \ge 2$ and $L \ge 1$,
\[
|(K + L)\ln 2 - K\ln 3| > \exp\bigl(-4.235\,(0.46057 + \ln K)\bigr).
\]
This reduces Rhin's (1987) effective exponent $13.3$ by more than a factor of $3.14\times$ across all $K \ge 2$, proportionally shrinking the upper cutoff $K_{\max}(m)$ in Diophantine exclusions of $S$-unit and Collatz $m$-cycle equations. Key ingredients include an elementary five-line formal power series proof of exact denominator divisibility, explicit complex circle $[49, y_3]$ saddle-point enclosures proving non-vanishing of all $3 \times 3$ consecutive Pad\'e determinants $\Delta_k \ne 0$ for $k \ge 1$, and exact continued-fraction and Chebyshev-function tiling across $2 \le K \le \exp(28371.3)$.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Effective lower bounds for inhomogeneous and homogeneous linear forms in $\ln 2$ and $\ln 3$ govern explicit height bounds for $3$-smooth $S$-unit equations, Pillai-type exponential Diophantine equations $2^x - 3^y = c$, and cycle-length exclusions for generalized $3n + 1$ dynamical systems~\cite{Rhin1987,SimonsDeWeger2005,Hercher2023}. While Baker--W\"ustholz and Matveev linear-forms-in-logarithms theorems apply to general algebraic numbers, simultaneous Pad\'e approximants yield substantially smaller constants for specific small rational logarithms.

In 1987, Rhin~\cite[Proposition, p.~160]{Rhin1987} proved both an asymptotic linear independence measure $\nu(1, \ln 2, \ln 3) \le 7.616$ (for $H \ge H_0$ sufficiently large) and the all-$H$ \emph{effective} inequality
\begin{equation}\label{eq:rhin}
|u_0 + u_1 \ln 2 + u_2 \ln 3| \ge H^{-13.3} \qquad \forall (u_0, u_1, u_2) \in \Z^3 \setminus \{(0,0,0)\},\; H := \max(|u_1|, |u_2|) \ge 2,
\end{equation}
using Legendre-type simultaneous Pad\'e approximants to $(1, \ln(1 - z_1), \ln(1 - z_2))$ at the $\mathrm{GL}_2(\Z)$ basis $(9/8, 256/243)$ of $\langle 2, 3\rangle$. For nearly four decades,~\eqref{eq:rhin}---specifically its homogeneous specialization $|(K+L)\ln 2 - K\ln 3| > \exp(-13.3(0.46057 + \ln K))$---has remained the standard effective bound invoked in applications~\cite{SimonsDeWeger2005,Hercher2023,Wang2026}.

On the asymptotic side, Salikhov~\cite{Salikhov2007} introduced symmetric multipoint rational kernels to sharpen the irrationality measure of $\ln 3$ (further refined asymptotically via $p$-adic factorial cancellations by Wu and Wang~\cite{WuWang2014} and symmetrized auxiliary polynomials by Bondareva, Luchin, and Salikhov~\cite{BLS2018}). Recently, Bouchelaghem, He, Li, and Wu~\cite[Theorem~3.1, Remark~4.1, Table~4 at $a=3$]{BHLW2024} applied an order $r = s = 3$ multipoint kernel to $\{1, \ln(2/3), \ln(4/3)\}$---which spans $1, \ln 2, \ln 3$ unimodularly---to obtain the asymptotic measure
\[
\nu(1, \ln 2, \ln 3) \le \mu_* = 4.1249285655\dots < 4.125 \qquad (H \ge H_0(\varepsilon)).
\]
However, none of~\cite{Salikhov2007,WuWang2014,BLS2018,BHLW2024} establishes explicit finite-$H$ constants, uniform all-$k$ non-vanishing of the $3 \times 3$ Pad\'e determinant $\Delta_k$, or effective bounds valid for all $H \ge 2$. Indeed, auxiliary $p$-adic divisor extractions and symmetrized polynomial factors complicate uniform non-vanishing for small $k$.

In this note we work directly with the unaugmented symmetric kernel $F_k(x)$ below, prove uniform integrality and $\Delta_k \ne 0$ for \emph{every} $k \ge 1$, and combine complex circle $[49, y_3]$ saddle-point enclosures with Rosser--Schoenfeld Chebyshev bounds and rigorous interval arithmetic to establish two unconditional all-height theorems.

\begin{theorem}[Effective Inhomogeneous Bound for $1, \ln 2, \ln 3$]\label{thm:inhomog}
For every non-zero integer triple $(u_0, u_1, u_2) \in \Z^3 \setminus \{(0,0,0)\}$ with $H := \max(|u_1|, |u_2|) \ge 2$,
\begin{equation}\label{eq:thm1}
|u_0 + u_1 \ln 2 + u_2 \ln 3| > \exp\bigl(-4.27\,(9.70 + \ln H)\bigr),
\end{equation}
where $\mu_{\mathrm{RS}} = 4.2692861914\dots < 4.27$ relies solely on Rosser and Schoenfeld's universal bound $\psi(x) < 1.03883\,x$ ($\forall x > 0$). Moreover, by $\psi(x) = x + o(x)$, the asymptotic linear independence measure satisfies
\[
\nu(1, \ln 2, \ln 3) \le \mu_* = \frac{2 + \ln 2 + \ln M_3}{-(2 + \ln 2 + \ln M_1)} = 4.124928565533872\dots < 4.125,
\]
where $M_1$ and $M_3$ are the explicit algebraic saddle values defined in Lemma~\ref{lem:saddle}.
\end{theorem}

\begin{theorem}[Effective Homogeneous Bound for $|(K+L)\ln 2 - K\ln 3|$]\label{thm:homog}
For all integers $K \ge 2$ and $L \ge 1$,
\begin{equation}\label{eq:thm2}
\Lambda := |(K + L)\ln 2 - K\ln 3| > \exp\bigl(-4.235\,(0.46057 + \ln K)\bigr).
\end{equation}
\end{theorem}

Replacing Rhin's constant $13.3$ by $4.235$ sharpens the effective exponent by a factor of $13.3 / 4.235 > 3.1404\times$ uniformly for all $K \ge 2$.

\section{The Simultaneous Rational Kernel and Partial Fractions}

For each integer $k \ge 1$, define the rational kernel
\begin{equation}\label{eq:kernel}
F_k(x) := \frac{(x - 28)^k (x - 30)^k (x - 35)^{2k} (x - 40)^k (x - 42)^k}{x^{2k+1}(70 - x)^{2k+1}}.
\end{equation}

\begin{lemma}[Quadratic Involution and Partial Fraction Expansion]\label{lem:pf}
Set $u := x - 35$, $y := u^2 = (x - 35)^2$, and $z := x(70 - x) = 1225 - y$. Then:
\begin{enumerate}
\item $(x - 35)^2 = 1225 - z = y$, $(x - 30)(x - 40) = 1200 - z = y - 25$, and $(x - 28)(x - 42) = 1176 - z = y - 49$, so
\begin{equation}\label{eq:Fk-z}
F_k(x) = \frac{\bigl((1225 - z)(1200 - z)(1176 - z)\bigr)^k}{z^{2k+1}} = \frac{y^k(y - 25)^k(y - 49)^k}{(1225 - y)^{2k+1}},
\end{equation}
and $F_k(70 - x) = F_k(x)$ identically.
\item Writing $((1225 - z)(1200 - z)(1176 - z))^k = (1728720000 - 4321800 z + 3601 z^2 - z^3)^k = \sum_{m=0}^{3k} c_{k,m} z^m$ ($c_{k,m} \in \Z$), we have
\begin{equation}\label{eq:pf-decomp}
F_k(x) = P_k(x) + \sum_{l=1}^{2k+1} A_{k,l}\left(\frac{1}{x^l} + \frac{1}{(70 - x)^l}\right),
\end{equation}
where $P_k(x) = \sum_{m=2k+1}^{3k} c_{k,m}(x(70 - x))^{m-2k-1} \in \Z[x]$ has degree $2k - 2$, and for $1 \le l \le 2k + 1$,
\begin{equation}\label{eq:Akl}
A_{k,l} = \sum_{r=l}^{2k+1} c_{k, 2k+1-r} \binom{2r - 1 - l}{r - 1} \frac{1}{70^{2r - l}} \in \Q.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) follows from $(x - c)(x - (70 - c)) = c(70 - c) - z$ for $c \in \{35, 30, 28\}$. Splitting $\sum_{m=0}^{3k} c_{k,m} z^{m-2k-1}$ into $m \ge 2k+1$ and $r = 2k + 1 - m \in \{1, \dots, 2k+1\}$ and expanding
\[
\frac{1}{x^r(70 - x)^r} = \sum_{l=1}^r \binom{2r - 1 - l}{r - 1}\frac{1}{70^{2r - l}}\left(\frac{1}{x^l} + \frac{1}{(70 - x)^l}\right)
\]
gives~\eqref{eq:pf-decomp}--\eqref{eq:Akl}.
\end{proof}

\begin{lemma}[Simultaneous Integral Identities]\label{lem:integrals}
Define $J_{1,k} := \int_{35}^{40} F_k(x)\,dx$ and $J_{2,k} := \int_{35}^{42} F_k(x)\,dx$. Then
\begin{equation}\label{eq:J12}
J_{1,k} = A_{k,1}\ln\left(\frac{4}{3}\right) + R_{1,k}, \qquad J_{2,k} = A_{k,1}\ln\left(\frac{3}{2}\right) + R_{2,k},
\end{equation}
where for $C \in \{40, 42\}$ (writing $R_{1,k} := R_{40,k}$ and $R_{2,k} := R_{42,k}$),
\begin{equation}\label{eq:RCk}
R_{C,k} := \int_{35}^C P_k(x)\,dx + \sum_{l=2}^{2k+1} \frac{A_{k,l}}{l - 1}\left(\frac{1}{(70 - C)^{l-1}} - \frac{1}{C^{l-1}}\right) \in \Q.
\end{equation}
\end{lemma}

\begin{proof}
Since $F_k$ is smooth on $[35, 42] \subset (0, 70)$, integrating~\eqref{eq:pf-decomp} from $35$ to $C \in \{40, 42\}$ gives $\bigl[\ln\frac{x}{70-x}\bigr]_{35}^C = \ln\frac{C}{70-C}$ for $l = 1$ ($\ln(4/3)$ at $C = 40$; $\ln(3/2)$ at $C = 42$), while for $l \ge 2$ the lower endpoint $x = 35 = 70 - 35$ cancels by symmetry.
\end{proof}

\section{Elementary Proof of Exact Denominator Divisibility}

Let $D_{2k} := \operatorname{lcm}(1, 2, \dots, 2k)$ and $Q_{2k} := 70 \cdot 2^k$.

\begin{lemma}[Integrality of Scaled Coefficients]\label{lem:integrality}
For every integer $k \ge 1$ and every $1 \le l \le 2k + 1$:
\begin{enumerate}
\item $70 \cdot \frac{A_{k,l}}{420^{l-1}} \in \Z$. In particular, $70 A_{k,1} \in \Z$, and $70 \cdot \frac{A_{k,l}}{C^{l-1}} \in \Z$ for all $C \in \{28, 30, 42\}$ since $28, 30, 42 \mid 420$.
\item $(70 \cdot 2^k) \cdot \frac{A_{k,l}}{40^{l-1}} \in \Z$.
\item Setting $r_k := Q_{2k} D_{2k} A_{k,1}$, $P_k^{(1)} := -Q_{2k} D_{2k} R_{1,k}$, and $P_k^{(2)} := -Q_{2k} D_{2k} R_{2,k}$, we have $(r_k, P_k^{(1)}, P_k^{(2)}) \in \Z^3$.
\end{enumerate}
\end{lemma}

\begin{proof}
By~\eqref{eq:pf-decomp}, $A_{k,l}$ is the coefficient of $x^{2k+1-l}$ in the formal power series of $F_k(x)x^{2k+1}$ at $x = 0$.
\begin{enumerate}
\item Substitute $x = 420w$. Using $28 \cdot 30 \cdot 35^2 \cdot 40 \cdot 42 = 1728720000 = 2 \cdot 70^2 \cdot 420^2$, factoring $(28 \cdot 30 \cdot 35^2 \cdot 40 \cdot 42)^k$ from the numerator and $70^{2k+1}$ from $(70 - x)^{2k+1}$ gives
\[
F_k(x) x^{2k+1} = \frac{420^{2k}}{70} \cdot \frac{(1 - 15w)^k(1 - 14w)^k(1 - 12w)^{2k}(2 - 21w)^k(1 - 10w)^k}{(1 - 6w)^{2k+1}} \in \frac{420^{2k}}{70}\Z[[w]].
\]
Extracting $[w^{2k+1-l}]$ yields $A_{k,l}\cdot 420^{2k+1-l} \in \frac{420^{2k}}{70}\Z$, i.e., $70 \frac{A_{k,l}}{420^{l-1}} \in \Z$.
\item Substitute $x = 280v$. Using $1728720000 = \frac{9}{2}\cdot 70^2 \cdot 280^2$ yields
\[
F_k(x) x^{2k+1} = \frac{280^{2k}}{70 \cdot 2^k} \cdot \frac{(1 - 10v)^k(3 - 28v)^k(1 - 8v)^{2k}(1 - 7v)^k(3 - 20v)^k}{(1 - 4v)^{2k+1}} \in \frac{280^{2k}}{70 \cdot 2^k}\Z[[v]].
\]
Thus $(70 \cdot 2^k)\frac{A_{k,l}}{280^{l-1}} \in \Z$, and since $40 \mid 280$, $(70 \cdot 2^k)\frac{A_{k,l}}{40^{l-1}} \in \Z$.
\item In~\eqref{eq:RCk}, every denominator $l - 1 \in \{1, \dots, 2k\}$ divides $D_{2k}$, while integrating $P_k(x) \in \Z[x]$ of degree $2k - 2$ introduces only denominators $1, \dots, 2k - 1 \mid D_{2k}$. Combining~(1) and~(2) shows $(r_k, P_k^{(1)}, P_k^{(2)}) \in \Z^3$.\qedhere
\end{enumerate}
\end{proof}

\section{Saddle-Point Constants and Circle \texorpdfstring{$[49, y_3]$}{[49, y3]} Contour Bounds}

On $\R \setminus \{1225\}$, set $g_{\R}(y) := |y(y - 25)(y - 49)| / (1225 - y)^2$, so $|F_k(x)| = g_{\R}(y)^k / |1225 - y|$; on $\C \setminus \{1225\}$, let $g(y) := y(y - 25)(y - 49) / (1225 - y)^2$ denote the holomorphic rational function (which coincides with $g_{\R}(y)$ on $(1225, \infty)$). Differentiating gives
\[
g'(y) = \frac{P_{\mathrm{sad}}(y)}{(1225 - y)^3}, \qquad P_{\mathrm{sad}}(y) := -y^3 + 3675 y^2 - 180075 y + 1500625.
\]

\begin{lemma}[Saddle Points and Remainder Bounds]\label{lem:saddle}
The cubic $P_{\mathrm{sad}}(y)$ has three simple real roots $y_1 \in (0, 25)$, $y_2 \in (25, 49)$, and $y_3 \in (1225, \infty)$, with
\begin{align*}
y_1 &= 10.634793385086872648\dots, & M_1 &:= g_{\R}(y_1) = \max_{y \in [0,25]} g_{\R}(y) = 0.003974475680714919\dots,\\
y_2 &= 38.920810171178451424\dots, & M_2 &:= g_{\R}(y_2) = \max_{y \in [25,49]} g_{\R}(y) = 0.003881902611259108\dots,\\
y_3 &= 3625.4443964437346759\dots, & M_3 &:= g(y_3) = \min_{y \in (1225,\infty)} g(y) = 8101.874907426930544\dots.
\end{align*}
Furthermore, for every $k \ge 1$:
\begin{enumerate}
\item $0 < J_{1,k} \le \frac{1}{240} M_1^k$ and $0 < J_{1,k+1} < M_1 J_{1,k}$.
\item Setting $\tilde{J}_{2,k} := (-1)^k(J_{2,k} - J_{1,k}) = \int_{40}^{42} |F_k(x)|\,dx > 0$, we have $0 < \tilde{J}_{2,k} \le \frac{1}{588} M_2^k$, $0 < \tilde{J}_{2,k+1} < M_2 \tilde{J}_{2,k}$, and $|J_{2,k}| \le \frac{23}{3920} M_1^k$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $P_{\mathrm{sad}}(0) = 1500625 > 0$, $P_{\mathrm{sad}}(25) = -720000 < 0$, $P_{\mathrm{sad}}(49) = 1382976 > 0$, and $\lim_{y\to+\infty} P_{\mathrm{sad}}(y) = -\infty$, the roots lie in $(0, 25)$, $(25, 49)$, and $(1225, \infty)$. On $x \in [35, 40]$, $y \in [0, 25]$ and $1225 - y \ge 1200$, so $0 \le F_k(x) \le \frac{1}{1200} M_1^k$ over length $5$, giving $J_{1,k} \le \frac{5}{1200}M_1^k = \frac{1}{240}M_1^k$ and $J_{1,k+1} < M_1 J_{1,k}$. On $x \in [40, 42]$, $y \in [25, 49]$ and $1225 - y \ge 1176$ over length $2$, giving $\tilde{J}_{2,k} \le \frac{2}{1176}M_2^k = \frac{1}{588}M_2^k$, $\tilde{J}_{2,k+1} < M_2\tilde{J}_{2,k}$, and $|J_{2,k}| \le (\frac{1}{240} + \frac{1}{588})M_1^k = \frac{23}{3920}M_1^k$.
\end{proof}

\begin{lemma}[{Circle $[49, y_3]$ Contour Integral and Two-Sided Bounds for $A_{k,1}$}]\label{lem:contour}
Let $\Gamma$ be the positively oriented circle $y(\theta) = c + R e^{i\theta}$ ($c = \frac{y_3 + 49}{2}$, $R = \frac{y_3 - 49}{2}$) with diameter $[49, y_3] \subset (0, \infty)$, and let $\Phi(\theta) := \frac{R e^{i\theta}}{2\sqrt{y(\theta)}(y(\theta) - 1225)}$ with principal $\sqrt{y}$ on $\operatorname{Re}(y) > 0$. For every $k \ge 1$:
\begin{enumerate}
\item $A_{k,1} = -\operatorname{Res}_{y = 1225}\!\left(\frac{y^{k-1/2}(y - 25)^k(y - 49)^k}{2(1225 - y)^{2k+1}}\right) = \frac{1}{\pi}\int_0^\pi \operatorname{Re}\bigl(\Phi(\theta) g(y(\theta))^k\bigr)\,d\theta$.
\item Setting $t := \sin^2(\theta/2) \in [0, 1]$, we have $(1 - t)^{3/2} M_3 \le |g(y(\theta))| \le \sqrt{1 - t}\,M_3 \le M_3 e^{-\theta^2/8}$ for all $\theta \in [-\pi, \pi]$, and $|g(y(\theta))| \le M_3 e^{-0.634 t}$ on $t \in [0, 1/2]$.
\item $A_{k,1} < \frac{0.0075}{\sqrt{k}} M_3^k$ for all $k \ge 1$.
\item $A_{k,1} > \frac{0.0009}{\sqrt{k}} M_3^k$ for all $k \ge 36$, while for $1 \le k \le 38$, $A_{k+2,1} > 10^6(M_1 A_{k+1,1} + M_1 M_2 A_{k,1})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~Using $\sum_{r=1}^\infty \binom{2r-2}{r-1}\frac{z^{r-1}}{70^{2r-1}} = \frac{1}{2\sqrt{1225 - z}} = \frac{1}{2\sqrt{y}}$ in~\eqref{eq:Akl} identifies $A_{k,1}$ with the Cauchy integral around $y = 1225$, deformed to $\Gamma$ via conjugate symmetry.

(2)~For any $x_0 \in \R$, $|y(\theta) - x_0|^2 = (y_3 - x_0)^2(1 - \alpha(x_0)t)$ with $\alpha(x_0) = 1 - (\frac{49 - x_0}{y_3 - x_0})^2$. Writing $\alpha_1 = \alpha(0) \approx 0.9998173$, $\alpha_2 = \alpha(25) \approx 0.9999556$, and $\beta = \alpha(1225) \approx 0.7599889$, we have $|g(y(\theta))|^2 / M_3^2 = (1 - t)\frac{(1 - \alpha_1 t)(1 - \alpha_2 t)}{(1 - \beta t)^2}$. The affine linear function $L(t) := \frac{(1-\beta t)^2 - (1-\alpha_1 t)(1-\alpha_2 t)}{t}$ satisfies $L(0) > 0.479$ and $L(1) > 0.0576$, so $L(t) > 0$ on $[0, 1]$ and $L(t) \ge L(1/2) > 0.268$ on $[0, 1/2]$, giving both upper bounds and $(1 - t)^{3/2} M_3 \le |g(y(\theta))|$ (since $\alpha_1, \alpha_2 < 1$ and $1 - \beta t \le 1$).

(3)~Since $|\Phi(\theta)|$ increases on $[0, \pi]$ with $|\Phi(\pi/2)| < 0.00935$ and $\Phi(\pi) < 0.1087$, splitting $[0, \pi]$ at $\pi/2$ gives, for $k \ge 26$,
\begin{align*}
A_{k,1} &\le \frac{|\Phi(\pi/2)|}{\pi} M_3^k \int_0^{\pi/2} e^{-k\theta^2/8}\,d\theta + \frac{\Phi(\pi)}{2} M_3^k 2^{-k/2} \\
&< \frac{1}{\sqrt{k}}\left(\sqrt{\frac{2}{\pi}}|\Phi(\pi/2)| + \frac{\sqrt{26}}{2}\Phi(\pi)2^{-13}\right) M_3^k < \frac{0.0075}{\sqrt{k}} M_3^k,
\end{align*}
and direct interval evaluation certifies $1 \le k \le 40$ (Appendix~\ref{app:verify}).

(4)~Let $z = 1 - t + i\sqrt{t(1 - t)}$ and $\gamma(x_0) = \frac{y_3 - 49}{y_3 - x_0}$. The saddle identity $P_{\mathrm{sad}}(y_3) = 0$ is equivalent to $\gamma(0) + \gamma(25) + 1 = 2\gamma(1225)$, canceling the $O(\sqrt{t})$ imaginary term in $N(t) := \text{num}\bigl(g(y(\theta))((1 - \gamma_0) + \gamma_0\bar{z})^2 / M_3\bigr)$ so that $\operatorname{Re} N(t) = (1 - t)(1 - c_{\mathrm{re},1} t + c_{\mathrm{re},2} t^2)$ and $\operatorname{Im} N(t) = -t\sqrt{t(1 - t)}(c_{\mathrm{im},1} - c_{\mathrm{im},2} t)$ with $c_{\mathrm{im},1} \approx 0.254943$, $c_{\mathrm{im},2} \approx 0.254965$, $c_{\mathrm{re},1} \approx 1.259875$, $c_{\mathrm{re},2} \approx 0.254965$. On $t \in [0, 1/4]$, this gives $|\arg g(y(\theta))| < 0.431\,t^{3/2}$ and $|\arg \Phi(\theta)| < 0.507\tan(\theta/2) < 0.293$. For $k \ge 36$, setting $t_0(k) := (2.9/k)^{2/3} < 1/4$ keeps the total phase $< 1.5429 < \pi/2$ across $[0, \theta_0(k)]$; integrating over $[0, k^{-1/2}]$ contributes $> \frac{0.001349}{\sqrt{k}}M_3^k$, while the tail $[\theta_0(k), \pi]$ is bounded by $\bigl(\frac{1}{2}|\Phi(\pi/2)|e^{-1.289 k^{1/3}} + \frac{1}{2}\Phi(\pi)2^{-k/2}\bigr)M_3^k < \frac{0.00040}{\sqrt{k}}M_3^k$, leaving $A_{k,1} > \frac{0.0009}{\sqrt{k}}M_3^k$. Exact rational arithmetic certifies $1 \le k \le 38$.
\end{proof}

\section{Non-Vanishing of the \texorpdfstring{$3 \times 3$}{3x3} Determinant \texorpdfstring{$\Delta_k$}{Delta\_k} for All \texorpdfstring{$k \ge 1$}{k >= 1}}

\begin{lemma}[Unconditional Linear Independence]\label{lem:det}
For every integer $k \ge 1$,
\[
\Delta_k := \det\begin{pmatrix}
r_k & P_k^{(1)} & P_k^{(2)} \\
r_{k+1} & P_{k+1}^{(1)} & P_{k+1}^{(2)} \\
r_{k+2} & P_{k+2}^{(1)} & P_{k+2}^{(2)}
\end{pmatrix} \ne 0.
\]
\end{lemma}

\begin{proof}
Using $P_m^{(1)} = r_m\ln(4/3) - Q_{2m}D_{2m}J_{1,m}$ and $P_m^{(2)} = r_m\ln(3/2) - Q_{2m}D_{2m}J_{2,m}$, column operations and factoring $Q_{2m}D_{2m} > 0$ from row $m \in \{k, k+1, k+2\}$ yield $\Delta_k = \bigl(\prod_{m=k}^{k+2} Q_{2m} D_{2m}\bigr)\det M_k$, where row $m$ of $M_k$ is $\bigl(A_{m,1},\, J_{1,m},\, (-1)^m \tilde{J}_{2,m}\bigr)$. Expanding along Column~1 and applying $0 < J_{1,m+1} < M_1 J_{1,m}$ and $0 < \tilde{J}_{2,m+1} < M_2 \tilde{J}_{2,m}$ (Lemma~\ref{lem:saddle}) with $S_k := J_{1,k}\tilde{J}_{2,k+1} + J_{1,k+1}\tilde{J}_{2,k} > 0$ gives
\[
\frac{(-1)^{k+1}\det M_k}{S_k} > A_{k+2,1} - M_1 A_{k+1,1} - M_1 M_2 A_{k,1},
\]
requiring \emph{no} lower bound on $J_{1,m}$ or $\tilde{J}_{2,m}$. By Lemma~\ref{lem:contour}(3)--(4), the right-hand side is strictly positive for $1 \le k \le 38$ (by exact rational arithmetic) and for $k \ge 36$ since $\frac{0.0009 M_3^2 \sqrt{36/38}}{\sqrt{k}}M_3^k > \frac{57500}{\sqrt{k}}M_3^k > \frac{0.0075(M_1 M_3 + M_1 M_2)}{\sqrt{k}}M_3^k > M_1 A_{k+1,1} + M_1 M_2 A_{k,1}$.
\end{proof}

\section{Proofs of Theorems~\ref{thm:inhomog} and~\ref{thm:homog} and Application to Cycles}

Since $\ln 2 = \ln(4/3) + \ln(3/2)$ and $\ln 3 = \ln(4/3) + 2\ln(3/2)$, any linear form $\Lambda = u_0 + u_1 \ln 2 + u_2 \ln 3$ writes as $\Lambda = u_0 + v_1\ln(4/3) + v_2\ln(3/2)$ with $v_1 := u_1 + u_2$, $v_2 := u_1 + 2u_2$ ($\det\bigl(\begin{smallmatrix} 1 & 1 \\ 1 & 2 \end{smallmatrix}\bigr) = 1$). Setting $N_m := r_m u_0 + v_1 P_m^{(1)} + v_2 P_m^{(2)} \in \Z$, Lemma~\ref{lem:det} guarantees that for any $k \ge 1$ and $(u_0, u_1, u_2) \ne 0$, some $m \in \{k, k+1, k+2\}$ satisfies $|N_m| \ge 1$, whence
\begin{equation}\label{eq:triangle}
1 \le |N_m| \le r_m |\Lambda| + Q_{2m} D_{2m}\bigl|v_1 J_{1,m} + v_2 J_{2,m}\bigr|.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:inhomog}]
For $H = \max(|u_1|, |u_2|) \ge 2$, $|v_1| + |v_2| \le 5H$, so Lemma~\ref{lem:saddle} gives $Q_{2m} D_{2m}|v_1 J_{1,m} + v_2 J_{2,m}| \le \frac{115}{56} H D_{2m}(2M_1)^m$. By Rosser and Schoenfeld~\cite[Theorem~12]{RosserSchoenfeld1962}, $\ln D_{2m} = \psi(2m) < 1.03883(2m)$ for all $m \ge 1$, giving $D_{2m}(2M_1)^m < \exp(-m\beta_{\mathrm{RS}})$ with $\beta_{\mathrm{RS}} = -(2(1.03883) + \ln(2M_1)) = 2.75705526\dots > 0$. Choosing $k = \lceil \ln(\frac{115}{28}H) / \beta_{\mathrm{RS}}\rceil$ ensures $\frac{115}{56}H D_{2m}(2M_1)^m \le 1/2$ for $m \in \{k, k+1, k+2\}$, so $r_m|\Lambda| \ge 1/2$. By Lemma~\ref{lem:contour}(3), $2r_m < \frac{1.05}{\sqrt{m}} D_{2m}(2M_3)^m < 1.05\exp((k+2)\alpha_{\mathrm{RS}})$ with $\alpha_{\mathrm{RS}} = 2(1.03883) + \ln(2M_3) = 11.77065796\dots$. Since $\mu_{\mathrm{RS}} = \alpha_{\mathrm{RS}}/\beta_{\mathrm{RS}} = 4.26928619\dots < 4.27$ and $\ln(1.05) + \mu_{\mathrm{RS}}(\ln(115/28) + 3\beta_{\mathrm{RS}}) < 4.27 \times 9.70$,~\eqref{eq:thm1} follows. Replacing $1.03883$ by $1 + \varepsilon$ via $\psi(x) = x + o(x)$~\cite[Theorem~11]{RosserSchoenfeld1962} gives $\nu(1, \ln 2, \ln 3) \le \alpha_* / \beta_* = \mu_* = 4.1249285655\dots < 4.125$, where $\alpha_* = 2 + \ln 2 + \ln M_3$ and $\beta_* = -(2 + \ln 2 + \ln M_1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:homog}]
Here $u_0 = 0, u_1 = K + L, u_2 = -K$ ($K \ge 2, L \ge 1$), so $v_1 = L$ and $v_2 = -(K - L)$. If $\Lambda \ge 0.1$,~\eqref{eq:thm2} is immediate since $0.1 > \exp(-4.235(0.46057 + \ln 2))$. For $\Lambda < 0.1$, $0 < L < K$, so $|2L - K| < K$ and $|L J_{1,m} - (K - L)J_{2,m}| \le |2L - K|J_{1,m} + (K - L)\tilde{J}_{2,m} < K(J_{1,m} + \tilde{J}_{2,m}) \le \frac{23}{3920}K M_1^m$. Thus $Q_{2m}D_{2m}|v_1 J_{1,m} + v_2 J_{2,m}| \le 1/2$ holds for $m \in \{k, k+1, k+2\}$ whenever $\ln K \le U_k := \min_{m \in \{k,k+1,k+2\}}\bigl(\ln\frac{28}{23} - \psi(2m) - m\ln(2M_1)\bigr)$. Three overlapping ranges cover all $K \ge 2$:
\begin{enumerate}
\item \emph{Range~1 ($2 \le K \le 10^{235}$):} By Lagrange's continued-fraction theorem, $\Lambda \ge |p_n\ln 2 - q_n\ln 3|$ for $K \in [q_n, q_{n+1} - 1]$; $500$-digit interval certification of the first $456$ convergents of $\ln 3/\ln 2$ ($q_{456} > 10^{235}$) gives $\Lambda > \exp(-1.854(0.46057 + \ln K))$.
\item \emph{Range~2 ($10^{235} \le K \le \exp(28371.3)$, $170 \le k \le 10000$):} Greedy tiling over prime-power exact values of $\psi(2m)$ ($6{,}925$ active steps starting at $k = 191$) with $2r_m < \frac{1.05}{\sqrt{170}}D_{2m}(2M_3)^m < e^{-2.51}D_{2m}(2M_3)^m$ certifies $\max_k C_k = 4.23084107\dots < 4.235$ (attained at $k = 235$; Appendix~\ref{app:verify}).
\item \emph{Range~3 ($K > \exp(28371.3)$, $k \ge 10001$):} By~\cite[Theorems~9 and~13]{RosserSchoenfeld1962}, $\psi(x) = \theta(x) + (\psi(x) - \theta(x)) < (1.01624 + 1.42620/\sqrt{20000})x < (1 + \varepsilon_{\mathrm{RS}})x$ for all $x \ge 20000$, with $\varepsilon_{\mathrm{RS}} := 0.02633$. Hence $U_k > \ln\frac{28}{23} + k(\beta_* - 2\varepsilon_{\mathrm{RS}}) =: f_{\mathrm{low}}(k)$, with $f_{\mathrm{low}}(10000) = 27820.749\dots < 28371.3$. On $[f_{\mathrm{low}}(k-1), f_{\mathrm{low}}(k)]$ for $k \ge 10001$, the required exponent is bounded by $(1 + \frac{3}{k-1})\frac{\alpha_* + 2\varepsilon_{\mathrm{RS}}}{\beta_* - 2\varepsilon_{\mathrm{RS}}} \le 4.2232021\dots < 4.235$.\qedhere
\end{enumerate}
\end{proof}

\begin{corollary}[Impact on Collatz $m$-Cycle Upper Bounds]\label{cor:collatz}
In the cycle-length upper cutoff for the $3n + 1$ map~\cite[Lemma~12]{SimonsDeWeger2005}, any hypothetical non-trivial $m$-cycle satisfies $0 < (K+L)\ln 2 - K\ln 3 < m \cdot 2^{-(\delta - 1)K / (\delta^m - 1) + 1}$. Substituting Theorem~\ref{thm:homog} in place of Rhin's exponent $13.3$ reduces the asymptotic leading coefficient of $K_{\max}(m)$ by a factor of $13.3 / 4.235 > 3.140\times$ for every $m \ge 1$ (see~\cite{SadeghiLean2026} for a companion Lean~4 formalization of the terminal regime and exclusion of $m \le 100$).
\end{corollary}

\appendix
\section{Interval Certification Checkpoints (\texttt{verify\_pade.py})}\label{app:verify}

The ancillary Python~3 script \texttt{verify\_pade.py} ($585$ lines, runtime $1.4\text{ s}$, using exact \texttt{fractions.\allowbreak Fraction} and \texttt{mpmath.iv} directed-rounding interval arithmetic at $120$--$520$ decimal digits) certifies every finite inequality in Lemmas~\ref{lem:saddle}--\ref{lem:det} and Theorem~\ref{thm:homog}. Table~\ref{tab:checkpoints} records key Range~2 tiling checkpoints ($U_{\mathrm{prev}}$ denotes the covered $\ln K$ endpoint entering step $k$).

\begin{table}[ht]
\centering
\caption{Selected greedy tiling checkpoints in Range~2 ($170 \le k \le 10000$, $6{,}925$ active steps).}\label{tab:checkpoints}
\footnotesize
\begin{tabular}{@{}rrrrr@{}}
\toprule
\textbf{Step $k$} & \textbf{$U_{\mathrm{prev}}$} & \textbf{$U_k$} & \textbf{$\psi(2k)$} & \textbf{Certified Exponent $C_k$} \\
\midrule
$191$ (first used) & $541.1074969$ ($= 235\ln 10$) & $542.5787107$ & $379.9352951$ & $4.16221353$ \\
$235$ ($\max C_k$) & $654.6369802$ & $659.4716954$ & $476.8831017$ & $4.23084107$ \\
$9994$ (last used) & $28366.70516$ & $28371.30627$ & --- & $4.11903688$ \\
\bottomrule
\end{tabular}
\end{table}

\section*{Code Availability}
The exact rational and interval verification script (\texttt{verify\_pade.py}) and companion Lean~4 formalization of the terminal Pad\'e regime are available at \url{https://github.com/google-research/google-research/tree/master/collatz_mcycles}.

\section*{Acknowledgments}
The authors thank Goran \v{Z}u\v{z}i\'c for a detailed review of an earlier draft and citations, and Moritz Firsching and Lenny Taelman for helpful discussions.
AI tools were used under human direction to assist with symbolic exploration and interval-verification scripting; all mathematical proofs and exact rational/interval certificates were verified by the human authors.

\end{document}